\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm}
\usepackage{newtxmath}
\usepackage{microtype}
\usepackage[margin=30mm,top=26mm,bottom=28mm]{geometry}
\usepackage{xcolor}
\usepackage{hyperref}

\input{glyphtounicode}
\definecolor{ink}{HTML}{174965}
\hypersetup{
  pdftitle={A free Furstenberg boundary without C*-simplicity},
  pdfauthor={Sven Raum},
  pdfsubject={Simplicity of reduced group C*-algebras of totally disconnected locally compact groups},
  colorlinks=true,
  allcolors=ink
}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\pr}{pr}
\begin{document}

\noindent\textsc{Research note}\hfill 29 December 2026\par
\smallskip\hrule
\begin{center}
  {\LARGE\bfseries A free Furstenberg boundary without \(C^*\)-simplicity\par}
  \smallskip
  \large Sven Raum (using Astra 6.3)
\end{center}

\begin{abstract}
  We construct a second countable, compactly generated, unimodular, totally disconnected locally compact group
  that acts freely on its Furstenberg boundary although its reduced group \(C^*\)-algebra
  has a nonzero proper ideal. This disproves a conjecture of Caprace, Kalantar and Monod.
  Also, by a theorem of Arimoto, the reduced crossed product of this action is simple.
\end{abstract}

\noindent
A locally compact group \(G\) is \emph{\(C^*\)-simple} if its reduced group
\(C^*\)-algebra \(C_r^*(G)\) is simple.
In 1975 Powers proved \(C^*\)-simplicity of the free group on two generators~\cite{P}.
For discrete groups, Kalantar and Kennedy~\cite[Theorem~6.2]{KK} characterised
\(C^*\)-simplicity by topological freeness of the action on the Furstenberg boundary
\(\partial_{\mathrm F}G\), the universal minimal strongly proximal compact \(G\)-space.
Breuillard, Kalantar, Kennedy and Ozawa~\cite[Theorem~1.1]{BKKO}
gave the equivalent criterion that the action be free.
By Kennedy~\cite[Theorems~1.1--1.2]{K}, a discrete group is \(C^*\)-simple
if and only if for each amenable subgroup and each finite set avoiding the
identity, some conjugate of the subgroup misses the set.

De la Harpe~\cite[Question~5]{H} asked whether there exists a second countable
nondiscrete locally compact \(C^*\)-simple group.
Raum~\cite[Theorem~A]{R} proved that every locally compact \(C^*\)-simple group
is totally disconnected. The work of Raum~\cite[Theorem~G]{R} and
Suzuki~\cite[Proposition]{S} shows that certain relative profinite completions
of Baumslag--Solitar groups are \(C^*\)-simple
(see~\cite{RE} for the corrected proof).
For further examples, see Suzuki~\cite{S} and Mukohara~\cite[Theorem~4.3]{M}.
In fact every totally disconnected locally compact (tdlc) group embeds as an open
subgroup of a \(C^*\)-simple group~\cite[Theorem~3.1]{S2}.

Caprace and Monod~\cite[Problem~8.1]{CM18} asked for a characterisation of
\(C^*\)-simplicity of tdlc groups in terms of the Furstenberg boundary.%
\footnote{For works linked to arXiv in the references, we use the numbering of the linked preprints.}
Caprace, Le Boudec and Matte Bon~\cite[after Theorem~1.2]{CLM} asked more specifically
whether freeness characterises \(C^*\)-simplicity for locally compact groups.
For second countable locally compact groups, Caprace, Kalantar and Monod
\cite[Conjecture~6.1]{CKM} conjectured that even one boundary point with trivial
stabiliser suffices. By Le Boudec and Tsankov~\cite[Corollary~1.3]{LT} the stabiliser
map on \(\partial_{\mathrm F}G\) is continuous. Since the orbit of such a point is
dense, its existence is equivalent to freeness.

\begin{theorem}\label{thm:main}
  There exists a second countable, nondiscrete tdlc group \(G\) acting freely on
  \(\partial_{\mathrm F}G\) for which \(C_r^*(G)\) has a proper nonzero closed
  two-sided ideal. The group can be chosen compactly generated and unimodular.
\end{theorem}

Theorem~\ref{thm:main} gives a negative answer to the question in~\cite{CLM} and rules out
freeness as a solution to the broader problem in~\cite{CM18}.
It also disproves both Conjectures~6.1 and~6.2 of~\cite{CKM}.
The latter predicts simplicity of the \(C^*\)-algebra of the quasi-regular
representation associated with the stabiliser at each continuity point.
Here every stabiliser is trivial, so the representation is regular.

For discrete groups \(C^*\)-simplicity is also equivalent to simplicity of
\(C(\partial_{\mathrm F}G)\rtimes_r G\)~\cite[Theorem~6.2]{KK}.
Arimoto~\cite[Theorem~A]{A} proved that this crossed product is simple for
second countable tdlc groups admitting a topologically free boundary.
Thus in our examples the crossed product is simple even though \(C_r^*(G)\) is not.
For the Neretin groups with \(d,k\ge2\) both algebras are simple.
Caprace, Le Boudec and Matte Bon
\cite[Theorem~1.2 and Corollary~1.4]{CLM} proved freeness on the Furstenberg
boundary, and Kamagami~\cite[Theorem~5.4]{Ka} proved \(C^*\)-simplicity.

\section*{AI methodology}

In a single response to one prompt via the chat interface, Astra 6.3 provided
the mathematical core of the results. MathInery~\cite{MathInery} subsequently revised the note
following the author's written and spoken annotations.

\section*{Notation and conventions}

For a locally compact group \(G\), write \(\mathcal A=C_r^*(G)\) and let
\(\lambda\) be the left regular representation on \(L^2(G)\).
We write \(\lambda_s\) for the unitary associated with \(s\in G\) and
\(\lambda(f)\) for convolution by \(f\in C_c(G)\) with respect to a fixed left Haar measure.
On compact subgroups we use probability Haar measure. For each compact open
subgroup \(V\le G\), the operator
\[
  p_V=\int_V\lambda_v\,dv\in\mathcal A
\]
is the orthogonal projection onto the \(V\)-fixed vectors.
A product of subspaces denotes the linear span of the products of their elements.

\section{An ideal detected by sign characters}\label{sec:ideal}

The proof turns on the difference between a fixed compact set and one chosen
for a finite list of conjugates. Recall that a closed subgroup \(H\) of a locally
compact group \(G\) is \emph{relatively amenable} if it preserves a probability
measure on every compact \(G\)-space. It is \emph{confined} if some compact
\(C\subset G\setminus\{e\}\) meets every conjugate of \(H\).
By~\cite[Theorem~1.2]{CLM}, \(G\) acts freely on \(\partial_{\mathrm F}G\)
if and only if no relatively amenable closed subgroup is confined.

In particular, when the action is free, no such \(C\) meets every conjugate of
a compact open subgroup \(K\), since \(K\) is amenable.
To exhibit a proper ideal we shall find a continuous sign character \(\chi\)
on a compact open subgroup such that \(\chi^{-1}(-1)\) meets each of finitely
many prescribed conjugates of \(K\). Both the character and its domain may
depend on the list of conjugates.

\begin{lemma}\label{lem:ideal}
  Let \(U\le K\) be compact open subgroups of \(G\).
  Suppose that for every finite \(S\subset G\) there are a compact open subgroup
  \(L\ge K\) and a continuous character \(\chi\colon L\to\{1,-1\}\) such that
  \begin{equation}\label{eq:sign}
    \begin{aligned}
       & \chi|_U=1\quad\text{and}                                      \\
       & \text{for every }s\in S\text{ there is }h_s\in L\cap sKs^{-1}
      \text{ such that }\chi(h_s)=-1.
    \end{aligned}
  \end{equation}
  Then \(\dist(p_U,\overline{\mathcal A p_K\mathcal A})=1\).
  In particular \(\mathcal A\) is not simple.
\end{lemma}

\begin{proof}
  The distance is at most one since \(\|p_U\|=1\) and the ideal contains zero.
  For the reverse inequality we first show that it suffices to estimate
  \(\|p_U-x\|\) for finite sums
  \[
    x=\sum_{s\in S}\lambda_s p_K a_s,\qquad a_s\in\mathcal A.
  \]
  Indeed, \(\lambda_s p_K\) is convolution by a scalar multiple of the indicator
  of \(sK\), so it belongs to \(\mathcal A\). Since \(p_K^2=p_K\), each summand
  belongs to \(\mathcal A p_K\mathcal A\).
  For \(f\in C_c(G)\), convolution on the right by probability Haar measure on \(K\)
  gives a compactly supported function constant on each coset \(sK\).
  Only finitely many of these open cosets meet its support.
  Thus \(\lambda(f)p_K\) is a finite linear combination of the \(\lambda_s p_K\).
  As the operators \(\lambda(f)\) are dense in \(\mathcal A\), the sums \(x\)
  are dense in \(\overline{\mathcal A p_K\mathcal A}\).

  For the given \(S\), choose \(L,\chi\) as in~\eqref{eq:sign}.
  Consider the projection onto the \(\chi\)-isotypic subspace of \(L^2(G)\),
  \[
    q=\int_L\chi(\ell)\lambda_\ell\,d\ell.
  \]
  To see that this is indeed the projection, observe that Haar invariance
  and the fact that \(\chi\) is real give \(q^*=q\) and
  \(\lambda_\ell q=q\lambda_\ell=\chi(\ell)q\) for \(\ell\in L\).
  Thus every vector \(\xi\) in the range of \(q\) satisfies
  \(\lambda_\ell\xi=\chi(\ell)\xi\). Conversely, the integral fixes every such
  vector, so \(q^2=q\). In particular \(q\) fixes \(\chi\) extended by zero to
  \(G\), whence \(\|q\|=1\).
  Since \(\chi|_U=1\), averaging \(q\lambda_u=q\) over \(U\) gives \(qp_U=q\).

  For each \(s\in S\), take \(h_s\) as in~\eqref{eq:sign}.
  Since \(s^{-1}h_ss\in K\), we have
  \[
    q\lambda_s p_K=q\lambda_{h_s}\lambda_s p_K=-q\lambda_s p_K.
  \]
  Thus \(qx=\sum_{s\in S}q\lambda_s p_K a_s=0\).
  It follows that \(\|p_U-x\|\ge\|q(p_U-x)\|=\|q\|=1\).
  The ideal contains \(p_K\ne0\) and does not contain \(p_U\).
\end{proof}

Since \(p_K\le p_U\), the same distance formula holds for the ideal
\(\overline{Bp_KB}\) in the corner \(B=p_U\mathcal A p_U\).

\section{A non-\texorpdfstring{\(C^*\)}{C*}-simple group with free Furstenberg boundary}\label{sec:construction}

The construction draws on ideas of Suzuki~\cite{S,S2}.
By Propositions~\ref{prop:free-G} and~\ref{prop:ideal-G}, the group \(G\)
constructed below acts freely on its Furstenberg boundary and is not \(C^*\)-simple.
This proves the first assertion of Theorem~\ref{thm:main}.
In Section~\ref{sec:compact} we modify \(G\) to obtain a compactly generated
example while preserving unimodularity.

\paragraph{The construction.}
Let \(\Gamma_0\) be a cyclic group of order two and denote its generator by \(k_0\).
For \(n\ge1\), let \(t_n\) be a generator of a new infinite cyclic group.
Define
\[
  \begin{aligned}
    D_n      & =\Gamma_{n-1}*\langle t_n\rangle, &
    X_n      & =D_n/\Gamma_{n-1},                &
    o_n      & =\Gamma_{n-1}\in X_n,               \\
    A_n      & =\bigoplus_{x\in X_n}\mathbb Z/2, &
    \Gamma_n & =A_n\rtimes D_n,                  &
    k_n      & =\delta_{o_n}\in A_n.
  \end{aligned}
\]
In this restricted generalised wreath product, \(D_n\) permutes the coordinates
of \(A_n\) by left translation on \(X_n\).
Formally, \((d\cdot a)(x)=a(d^{-1}x)\) for \(a\in A_n\), \(d\in D_n\) and \(x\in X_n\).
Here \(\delta_x\) denotes the function supported at \(x\) with value \(1\).
We regard \(\Gamma_{n-1}\) as a subgroup of \(D_n\) and hence of \(\Gamma_n\).
It fixes \(o_n\), so it centralises \(k_n\).

For \(m\ge0\), give \(K_m=\prod_{j\ge m}\langle k_j\rangle\) the product topology
and put \(K=K_0\). Give each \(\Gamma_n\) the discrete topology and define
\(G_n=\Gamma_n\times K_{n+1}\) for all \(n\ge0\).
For \(n\ge1\), write \(K_n=\langle k_n\rangle\times K_{n+1}\).
We embed \(G_{n-1}\) into \(G_n\) by
\[
  \bigl(\gamma,(k_n^\epsilon,u)\bigr)
  \longmapsto
  \bigl((\epsilon\delta_{o_n},\gamma),u\bigr),
\]
where \(\gamma\in\Gamma_{n-1}\), \(\epsilon\in\mathbb Z/2\) and \(u\in K_{n+1}\).
Indeed, \(\Gamma_{n-1}\) centralises \(\langle k_n\rangle\) and intersects it
trivially, so these two subgroups generate their direct product in \(\Gamma_n\).
The resulting embedding of discrete groups is open.
Taking its product with the identity on \(K_{n+1}\) gives an open topological embedding.

We now give \(G=\bigcup_{n\ge0}G_n\) the group topology in which all stages
are open with their given topologies. Each \(\Gamma_n\) is countable by induction.
Thus each stage is second countable and unimodular, and so is \(G\).
The infinite compact open subgroup \(G_0=K\) has the \(K_m\) as a neighbourhood
basis at \(e\). In particular \(G\) is nondiscrete and totally disconnected.

By construction, each discrete quotient \(G_n/K_{n+1}\cong\Gamma_n\) has a nontrivial
amenable radical. For \(n=0\) the radical is \(\Gamma_0\) itself, and for \(n\ge1\)
it contains the nontrivial abelian normal subgroup \(A_n\).
By the classical criterion~\cite[Proposition~3]{H}, none of these quotients is \(C^*\)-simple.
Thus Suzuki's simplicity criterion~\cite[Proposition]{S} does not apply to this sequence.

\begin{proposition}\label{prop:free-G}
  The group \(G\) acts freely on its Furstenberg boundary.
\end{proposition}

\begin{proof}
  Let \(H\le G\) be closed and relatively amenable, and let \(C\subset G\setminus\{e\}\)
  be compact. Choose \(n\) large enough that \(C\subset G_n\) and \(C\cap K_{n+1}=\varnothing\).
  The quotient map \(\pi\colon G_{n+1}\to D_{n+1}\) kills \(A_{n+1}\) and \(K_{n+2}\).
  By the formula for the embedding, its restriction to \(G_n\) is the projection
  onto \(\Gamma_n\) with kernel \(K_{n+1}\). Hence \(\pi(C)\subset\Gamma_n\setminus\{e\}\).

  We claim that \(J=\pi(H\cap G_{n+1})\) is amenable.
  By~\cite[Lemma~11]{CM}, \(H\cap G_{n+1}\) is relatively amenable in the open
  subgroup \(G_{n+1}\). Pulling back compact \(D_{n+1}\)-spaces along \(\pi\)
  shows that \(J\) is relatively amenable in \(D_{n+1}\).
  Since \(D_{n+1}\) is discrete, \(J\) is amenable~\cite[Theorem~2(a)]{CM}.

  Write \(t=t_{n+1}\).
  By free product normal form the three subgroups \(t^i\Gamma_nt^{-i}\),
  \(i=0,1,2\), generate their free product.
  If \(J\) met each nontrivially, we could choose a nonidentity element
  from each intersection. These elements would generate a free product of
  three nontrivial cyclic groups inside \(J\). Such a free product is nonamenable.
  Indeed, consider the three disjoint sets of reduced words starting in the
  respective factors. Left multiplication by a nonidentity element of a factor
  sends the complement of the corresponding set into that set.
  An invariant mean would therefore give each set measure at least \(1/2\).

  Thus \(J\cap t^i\Gamma_nt^{-i}=\{e\}\) for some \(i\).
  Since \(\pi(C)\subset\Gamma_n\setminus\{e\}\), the image of
  \(t^iCt^{-i}\subset G_{n+1}\) misses \(J\).
  It follows that \(t^{-i}Ht^i\cap C=\varnothing\).
  The criterion recalled in Section~\ref{sec:ideal} proves freeness on \(\partial_{\mathrm F}G\).
\end{proof}

\paragraph{The sign characters.}
For \(0\le m\le n\), write \(K_{[m,n]}=\langle k_m,\ldots,k_n\rangle\le\Gamma_n\).
This is a product of \(n-m+1\) copies of \(\mathbb Z/2\).
We allow \(m\) to vary because the compactly generated example will use all the subgroups \(K_m\).

\begin{lemma}\label{lem:finite}
  Let \(0\le m\le n\) and let \(S\subset\Gamma_n\) be finite.
  There are a finite subgroup \(Q\le\Gamma_n\) containing \(K_{[m,n]}\)
  and a character \(\chi\colon Q\to\{1,-1\}\) such that
  \[
    \chi(k_m)=-1\quad\text{and}\quad
    \chi(k_j)=1\quad\text{for all }m<j\le n.
  \]
  Moreover, for every \(s\in S\) there is an integer \(j\) with \(m\le j\le n\) such that
  \begin{equation}\label{eq:conjugates}
    sk_js^{-1}\in Q\quad\text{and}\quad \chi(sk_js^{-1})=-1.
  \end{equation}
\end{lemma}

\begin{proof}
  Fix \(m\) and induct on \(n\).
  If \(n=m=0\), use the nontrivial character of \(\Gamma_0\).
  For \(n=m>0\), write \(s=(a_s,d_s)\) for \(s\in S\).
  Then \(sk_ms^{-1}=\delta_{d_so_m}\).
  Take \(Q\) to be the subgroup of \(A_m\) of functions supported on
  \(\{o_m\}\cup\{d_so_m:s\in S\}\).
  The character given by the parity of the sum of the coordinates takes
  the value \(-1\) on \(k_m\) and on each of these conjugates.

  Suppose \(n>m\).
  Write \(s=(a_s,d_s)\in A_n\rtimes D_n\) for \(s\in S\).
  Apply the induction hypothesis to the set of those \(d_s\) that lie in
  \(\Gamma_{n-1}\), obtaining \(Q'\) and \(\chi'\).
  Let \(Y\subset X_n\) be the union of the \(Q'\)-orbits of \(o_n\), all \(d_so_n\),
  and all points in the supports of the \(a_s\).
  Extending functions on \(Y\) by zero, we obtain the finite subgroup
  \(Q=(\mathbb Z/2)^Y\rtimes Q'\) of \(\Gamma_n\).
  It contains \(K_{[m,n]}\) since \(Q'\) contains \(K_{[m,n-1]}\) and \(o_n\in Y\).
  Define
  \[
    \chi(a,h)=(-1)^{\sum_{x\in Y\setminus\{o_n\}}a(x)}\chi'(h)
    \qquad ((a,h)\in Q).
  \]
  Since \(Q'\) fixes \(o_n\) and permutes \(Y\), the displayed parity is invariant under \(Q'\).
  Thus \(\chi\) is a character extending \(\chi'\), with \(\chi(k_n)=1\).

  If \(d_s\notin\Gamma_{n-1}\), then \(d_so_n\in Y\setminus\{o_n\}\).
  Hence \(sk_ns^{-1}=\delta_{d_so_n}\) belongs to \(Q\) and has sign \(-1\).
  If \(d_s\in\Gamma_{n-1}\), the induction hypothesis gives \(m\le j<n\)
  such that \(h=d_sk_jd_s^{-1}\) belongs to \(Q'\) and \(\chi'(h)=-1\).
  We have
  \[
    sk_js^{-1}=(a_s-h\cdot a_s,h)\in Q.
  \]
  The two functions \(a_s\) and \(h\cdot a_s\) have equal sums away from \(o_n\), so this conjugate still has sign \(-1\).
  This proves~\eqref{eq:conjugates}.
\end{proof}

\begin{proposition}\label{prop:ideal-G}
  For every \(m\ge0\) and every finite \(S\subset G\), the pair
  \(K_{m+1}\le K_m\) satisfies the sign condition~\eqref{eq:sign}
  of Lemma~\ref{lem:ideal}. In \(\mathcal A=C_r^*(G)\) the ideals
  \(I_m=\overline{\mathcal A p_{K_m}\mathcal A}\) form a strictly increasing chain
  \[
    I_0\subsetneq I_1\subsetneq I_2\subsetneq\cdots.
  \]
  In particular \(G\) is not \(C^*\)-simple.
\end{proposition}

\begin{proof}
  Fix \(m\ge0\) and a finite \(S\subset G\).
  Choose \(n\ge m\) with \(S\subset G_n\) and apply Lemma~\ref{lem:finite}
  to the projection of \(S\) into \(\Gamma_n\).
  The compact open subgroup \(L=Q\times K_{n+1}\) contains
  \(K_m=K_{[m,n]}\times K_{n+1}\).
  Extend \(\chi\) trivially to the second factor. Then \(\chi|_{K_{m+1}}=1\).
  Since the tail \(K_{n+1}\) commutes with every \(k_j\) for \(m\le j\le n\),
  equation~\eqref{eq:conjugates} gives, for each \(s\in S\), an element
  \(h_s=sk_js^{-1}\in L\cap sK_ms^{-1}\) with \(\chi(h_s)=-1\).

  Since \(p_{K_m}\le p_{K_{m+1}}\), we have \(I_m\subseteq I_{m+1}\).
  By Lemma~\ref{lem:ideal}, \(p_{K_{m+1}}\) does not belong to \(I_m\),
  whereas it belongs to \(I_{m+1}\).
  In particular \(p_{K_1}\notin\overline{\mathcal A p_K\mathcal A}\).
\end{proof}

For each finite \(S\), the compact set \(\chi^{-1}(-1)\) in this proof
misses \(e\) and meets \(sK_ms^{-1}\) for every \(s\in S\).
No fixed compact set disjoint from \(e\) can meet all conjugates of \(K_m\),
since Proposition~\ref{prop:free-G} rules out confinement of this compact subgroup.
For example, take \(m=0\) and \(S=\{t_n\}\) with \(n\ge1\).
The induction gives sign \(-1\) to \(t_nk_nt_n^{-1}=\delta_{t_no_n}\).
The original generators \(k_n\) tend to \(e\), so they eventually leave every
compact set disjoint from \(e\).

\section{A compactly generated example}\label{sec:compact}

We now modify the group \(G\) of Section~\ref{sec:construction}.
A shift carrying \(t_j\) to \(t_{j+1}\) will allow us to generate all these
elements from \(t_1\). The shift also contracts \(K\) to \(K_1\).
We shall use two copies with opposite shifts, so that every power expands
\(K\) or leaves it fixed in at least one factor. In that factor we can use
the sign characters of Proposition~\ref{prop:ideal-G}.

\begin{lemma}\label{lem:shift}
  There is an open embedding \(\alpha\colon G\to G\) sending \(k_j\) to \(k_{j+1}\)
  for \(j\ge0\) and \(t_j\) to \(t_{j+1}\) for \(j\ge1\).
\end{lemma}

\begin{proof}
  Start with the injection \(\Gamma_0\to\Gamma_1\) sending \(k_0\) to \(k_1\).
  Given the injection \(\Gamma_{n-1}\to\Gamma_n\), extend it to a homomorphism
  \(\alpha\colon D_n\to D_{n+1}\) by sending \(t_n\) to \(t_{n+1}\).
  Free product normal form proves injectivity and
  \[
    \alpha(D_n)\cap\Gamma_n=\alpha(\Gamma_{n-1}).
  \]
  Hence \(d\Gamma_{n-1}\mapsto\alpha(d)\Gamma_n\) defines an equivariant
  injection \(X_n\to X_{n+1}\) taking \(o_n\) to \(o_{n+1}\).
  Sending the coordinate generators along this injection embeds \(A_n\)
  into \(A_{n+1}\). Together these maps embed \(\Gamma_n\) into \(\Gamma_{n+1}\)
  and send \(k_n\) to \(k_{n+1}\).
  On the compact tails we use the coordinate shift.
  The maps on the stages agree on overlaps and take \(K\) homeomorphically
  onto the open subgroup \(K_1\). This gives the required open embedding.
\end{proof}

\paragraph{The construction.}
Fix the shift \(\alpha\) of Lemma~\ref{lem:shift}.
Let \(P\) be the direct limit of \(G\xrightarrow{\alpha}G\xrightarrow{\alpha}\cdots\) with open stages.
Write \(i_m\) for the inclusion of the \(m\)-th copy, so that \(i_m=i_{m+1}\alpha\).
The shift induces the automorphism \(\beta(i_m(g))=i_m(\alpha(g))\) of \(P\),
with inverse \(i_m(g)\mapsto i_{m+1}(g)\).
Identifying \(G\) with \(i_0(G)\), we have
\[
  P=\bigcup_{m\ge0}\beta^{-m}G,\qquad
  \beta|_G=\alpha\quad\text{and}\quad
  \beta^mK=K_m\quad(m\ge0).
\]
We let \(\mathbb Z\) act on \(N=P\times P\) by opposite shifts and define
\[
  W=N\rtimes_{\beta\times\beta^{-1}}\mathbb Z.
\]

\begin{proposition}\label{prop:compact}
  The group \(W\) is second countable, nondiscrete, compactly generated,
  unimodular and tdlc.
\end{proposition}

\begin{proof}
  As a countable union of open copies of \(G\), the group \(P\) is second
  countable and tdlc. The same holds for \(N\) and \(W\).
  The infinite compact open subgroup \(K\times K\) shows that \(W\) is nondiscrete.

  By induction \(\Gamma_n\) is generated by \(k_0,\ldots,k_n,t_1,\ldots,t_n\),
  since for \(n\ge1\) the \(D_n\)-orbit of \(k_n\) gives all coordinate generators of \(A_n\).
  Hence \(K\) and the \(t_j\) generate \(G\).
  We claim that \(K\times K\), the two copies of \(t_1\) and the generator of
  \(\mathbb Z\) generate \(W\). Indeed, conjugating by powers of the last generator
  gives all the \(t_j\) in each factor. We thus obtain each copy of \(G\) and,
  by further conjugation, each copy of \(\beta^{-m}G\).

  The open stages of \(P\) are unimodular, so \(P\) is unimodular.
  The Haar scaling factors of \(\beta\) and \(\beta^{-1}\) cancel.
  Consequently the action of \(\mathbb Z\) preserves Haar measure on \(N\),
  and \(W\) is unimodular.
\end{proof}

\begin{proposition}\label{prop:ideal-W}
  The group \(W\) is not \(C^*\)-simple.
\end{proposition}

\begin{proof}
  We first verify~\eqref{eq:sign} for \(K_1\le K\) in \(P\).
  Given a finite \(S\subset P\), choose \(m\ge0\) with \(\beta^mS\subset G\).
  Apply Proposition~\ref{prop:ideal-G} to \(\beta^mS\) and \(K_{m+1}\le K_m\).
  Since \(\beta^mK=K_m\) and \(\beta^mK_1=K_{m+1}\), pulling back the subgroup
  and character by \(\beta^m\) gives the required witnesses in \(P\).

  Now take a finite set of triples \(s=(x,y,d)\in W\) and apply this result
  separately to the sets of first and second coordinates.
  The product of the resulting compact open subgroups is open in \(W\) and
  contains \(K\times K\). The product character is trivial on \(K_1\times K_1\).
  For each triple we have
  \[
    s(K\times K)s^{-1}=x\beta^d(K)x^{-1}\times y\beta^{-d}(K)y^{-1}.
  \]
  For \(d\le0\) the first factor contains \(xKx^{-1}\), and for \(d\ge0\) the
  second contains \(yKy^{-1}\).
  Taking an element of sign \(-1\) in the indicated factor and the identity in
  the other gives~\eqref{eq:sign} for \(K_1\times K_1\le K\times K\).
  Lemma~\ref{lem:ideal} now gives a nonzero proper ideal in \(C_r^*(W)\).
\end{proof}

\begin{proposition}\label{prop:free-W}
  The group \(W\) acts freely on its Furstenberg boundary.
\end{proposition}

\begin{proof}
  We first transfer the nonconfinement property from \(G\) to \(P\).
  Let \(H\le P\) be closed and relatively amenable, and let \(C\subset P\setminus\{e\}\) be compact.
  Choose \(m\) such that \(C\subset\beta^{-m}G\).
  By~\cite[Lemma~11]{CM} the intersection of \(H\) with this open stage is relatively amenable there.
  Apply the argument of Proposition~\ref{prop:free-G} in that stage.
  Since the conjugating element lies in the stage, the resulting conjugate of
  \(H\) itself misses \(C\).

  The same conclusion holds for \(N=P\times P\).
  For a closed relatively amenable subgroup of \(N\), the closures of its
  projections are relatively amenable in \(P\), by pulling back compact actions.
  Given a compact \(C\subset N\setminus\{e\}\), choose open identity
  neighbourhoods \(V_1,V_2\) with \((V_1\times V_2)\cap C=\varnothing\).
  In each factor \(i\), conjugate the corresponding projection to avoid the
  compact set \(\pr_i(C)\setminus V_i\).
  A point of the resulting conjugate lying in \(C\) would belong to
  \(V_1\times V_2\), which is impossible.

  Now let \(H\le W\) be closed and relatively amenable.
  Since \(N\) is open, \(H\cap N\) is relatively amenable in \(N\).
  Direct the compact subsets of \(N\setminus\{e\}\) by inclusion.
  Choosing a conjugator \(z_i\in N\) for each such set gives
  \(z_i(H\cap N)z_i^{-1}\to\{e\}\) in the Chabauty space of \(N\).
  By compactness of the Chabauty space of \(W\), pass to a subnet with \(z_iHz_i^{-1}\to M\).
  Then \(M\cap N=\{e\}\).
  In fact a nonidentity point of this intersection would have a compact neighbourhood in \(N\) missing the identity.
  Its interior is open in \(W\), so \(z_iHz_i^{-1}\) would eventually meet the neighbourhood.
  This contradicts convergence of \(z_iHz_i^{-1}\cap N=z_i(H\cap N)z_i^{-1}\) to \(\{e\}\).

  Call the last coordinate of an element of \(W\) its degree.
  Since \(M\cap N=\{e\}\), the degree map \(W\to\mathbb Z\) is injective on \(M\).
  Thus \(M\) has at most one element in each degree.

  To move these elements we use a continuous homomorphism \(r\colon P\to\mathbb Z\).
  For \(j\ge1\), let \(r_j\colon G\to\mathbb Z\) count the exponent of \(t_j\).
  At each stage send \(t_j\), when present, to \(1\). Send the remaining
  \(t_i\), the groups \(\Gamma_0\) and \(A_i\), and the compact tail to zero.
  The free and semidirect product decompositions give compatible homomorphisms
  on the stages. Since \(r_j\) vanishes on \(K\), it is continuous.
  Since \(r_{j+1}\alpha=r_j\), the formula
  \[
    r(\beta^{-m}g)=r_{m+1}(g)\qquad(g\in G,\ m\ge0)
  \]
  defines \(r\) consistently on the open stages of \(P\).
  In particular \(r(t_1)=1\).
  For \(d>0\) we have \(\beta^d(t_1)=t_{1+d}\), while for \(d<0\) the formula
  gives \(r(\beta^d(t_1))=r_{1-d}(t_1)\). Hence \(r(\beta^d(t_1))=0\) whenever \(d\ne0\).

  Fix compact \(C\subset W\setminus\{e\}\).
  Only finitely many degrees occur in \(C\).
  For a nonidentity \((x,y,d)\in M\) of any such degree we have \(d\ne0\).
  Conjugation by \((t_1^a,e,0)\) changes the first coordinate to \(t_1^ax\beta^d(t_1^{-a})\), whose \(r\)-value is \(a+r(x)\).
  The \(r\)-values of the first coordinates of \(C\) form a finite set by continuity.
  Since only finitely many elements of \(M\) need to be moved,
  a single sufficiently large integer \(a\) moves \(M\) off \(C\).
  This conjugate of \(M\) still belongs to the closure of the conjugacy class of \(H\).
  Since missing a compact set is Chabauty open, some conjugate of \(H\) also misses \(C\).
  The criterion of~\cite[Theorem~1.2]{CLM} proves freeness on \(\partial_{\mathrm F}W\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
  By Propositions~\ref{prop:compact}, \ref{prop:ideal-W} and~\ref{prop:free-W},
  \(W\) has all the required properties.
\end{proof}

\begingroup
\small

\medskip
\noindent
\begin{minipage}{\linewidth}
  \textsc{Sven Raum}\\
  Institute of Mathematics, University of Potsdam, Campus Golm, Haus~9\\
  Karl-Liebknecht-Str.~24--25, D-14476 Potsdam OT Golm, Germany\\
  \href{mailto:sven.raum@uni-potsdam.de}{\texttt{sven.raum@uni-potsdam.de}}
\end{minipage}\par
\endgroup

\end{document}